\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.87in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{35465A}
\definecolor{sea}{HTML}{006D65}
\definecolor{blueink}{HTML}{214F8A}
\definecolor{clay}{HTML}{A74B1E}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Strengthened Polyhedral Relaxations for Tuza's Conjecture},
  pdfauthor={Matthew Teschke}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\T}{\mathcal T}
\newcommand{\Q}{\mathcal Q}
\newcommand{\PP}{\mathcal P}
\newcommand{\M}{\mathcal M}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathcal A}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\title{Strengthened Polyhedral Relaxations\\for Tuza's Conjecture}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
A fractional triangle packing can put weight two on a copy of $K_4$,
although no two of its triangles are edge-disjoint. Impose the correct
capacity one on every $K_4$, and write $L$ for the resulting maximum.
We prove that twice $L$ still pays for an integral triangle cover.
At the same time $L$ is at most $1.599$ times the maximum packing size.
Adding capacity two on every $K_5$ lowers the resulting maximum to at
most $1.598$ times the packing size. For $K_4$-free graphs the covering
bound survives all odd-set matching inequalities in the vertex links.
For general graphs we give a covering bound for selected five-cliques
with separated mixed overlaps, with an explicit overlap correction, and
exhibit an eight-vertex graph forcing a mixed overlap in every optimal
dual. The proofs use local deletions on the covering side and exchanges
in a maximum packing on the packing side. We give exact finite
certificates and describe three Lean~4 formalizations.
\end{abstract}

\section{What does a local constraint buy?}

In a finite simple graph $G$, let $\nu$ be the maximum number of
edge-disjoint triangles and $\tau$ the minimum number of edges meeting
every triangle. Tuza's conjecture, posed at Eger in 1981
\cite{eger,tuza}, asks whether $\tau\le 2\nu$. Writing $\nu^*$ for the
ordinary fractional triangle-packing maximum, Krivelevich \cite{kriv}
obtained the two fractional inequalities
\[
                 \tau\le 2\nu^*,\qquad \nu^*\le 2\nu .
\]
Four vertices illustrate why it is useful to study the two
inequalities together. On $K_4$ half a unit on each face gives $\nu^*=2$,
whereas $\nu=1$ and $\tau=2$. Correcting the packing value uses up
\emph{all} the room in the covering inequality. Can we make that
correction simultaneously on every four-clique? The table below
summarizes our bounds for the progressively tighter LP maxima
$L\ge J\ge H$ defined in Section~1.1.

\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
Theorem & Constraint & Conclusion & Proof check\\
\midrule
\ref{th:L} & Four-cliques & $\tau\le 2L$ & Lean\\
\ref{th:H} & Odd link sets, $K_4$-free & $\tau\le 2H$ & Lean\\
\ref{th:gap} & Four- and five-cliques & $L\le1.599\nu$, $J\le1.598\nu$ & Exact exchanges\\
 & Four-cliques alone & $4L\le7\nu$ & Lean\\
\ref{th:mix} & Selected five-cliques & $\tau\le2J_{\PP}+\sum_Q b_Q/12$ & Local certificates\\
\bottomrule
\end{tabular}
\end{center}
The last line has a structural hypothesis, specified below. The proof of
each covering theorem starts with the same choice. Either some edges
can be deleted cheaply, or the remaining fractional packing must use
enough of the graph to make a random cut effective.

\newpage
\subsection{The programs and the results}
Write $\T$ for the triangles and identify a clique with its vertex set.
We abbreviate $\{i,j,k\}$ to $ijk$ when the labels are single symbols.
For $y\in\mathbb R_{\ge0}^{\T}$ put
\[
 Y=\sum_{T\in\T}y_T,\qquad p_e=\sum_{T\supset e}y_T,\qquad
 y(S)=\sum_{T\subseteq S}y_T .
\]
All programs maximize $Y$. Start with $p_e\le1$ for every edge, giving
$\nu^*$. Add the following families of inequalities cumulatively.
\begin{align*}
 L=\nu^*_{K_4} &: & y(Q)&\le1 && (Q\text{ a four-clique}),\\
 J=\nu^*_{K_4,K_5} &: & y(P)&\le2 && (P\text{ a five-clique}),\\
 H=\nu^*_{\rm link} &: &
 \sum_{ij\in E(G[W])}y_{vij}&\le k &&
 (W\subseteq N(v),\ |W|=2k+1).
\end{align*}
Here $ij$ is unordered. At a vertex $v$ the link edges of a packing
form a matching. On five vertices three packed triangles would leave
one edge of $K_5$ unused, impossible by degree parity. The four-clique bound
is immediate. Thus every packing is feasible throughout.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=1pt}]
\foreach \x/\val/\col in {0/\nu/ink,2.95/H/sea,5.9/J/blueink,8.85/L/sea,11.8/\nu^*/ink}{
  \draw[\col!30,line width=.7pt] (\x-1.13,-.39)--(\x+1.13,-.39);
  \node[text=\col,font=\Large] at (\x,0) {$\val$};
}
\foreach \x in {1.475,4.425,7.375,10.325}
  \node[text=ink!80] at (\x,0) {$\le$};
\node at (0,-.75) {$1$};
\node at (2.95,-.75) {$[29/24,1.598]$};
\node at (5.9,-.75) {$[7/5,1.598]$};
\node at (8.85,-.75) {$[7/5,1.599]$};
\node at (11.8,-.75) {$2$};
\node[text=sea,font=\small] at (2.95,.72) {$\tau\le2H$ \,($K_4$-free)};
\node[text=sea,font=\small] at (8.85,.72) {$\tau\le2L$ \,(all graphs)};
\end{tikzpicture}
\caption{Below each value $Z$ is an enclosure of $\sup_{\nu>0} Z/\nu$ over
all graphs. Each lower endpoint is attained by an example. Different upper
bounds for $J$ and $L$ do not separate the two suprema.}
\label{fig:chain}
\end{figure}

Let $L_{\Q}$ use just the selected four-cliques $\Q$ and all edges.
Let $J_{\PP}$ use all four-cliques and just the selected five-cliques
$\PP$. We suppress $G$ in the notation.

\begin{theorem}[Four-clique covering]\label{th:L}
For every graph and every selection $\Q$, $\tau\le2L_{\Q}$.
In particular $\tau\le2L$, with equality on $K_4$.
\end{theorem}

\begin{theorem}[Link covering]\label{th:H}
If $G$ is $K_4$-free, then $\tau\le2H$.
\end{theorem}

\begin{theorem}[Packing gaps]\label{th:gap}
For every graph,
\[
 L\le \frac{1599}{1000}\nu,\qquad H\le J\le\frac{799}{500}\nu .
\]
There is also an elementary proof of $4L\le7\nu$.
For $G_i=K_i\vee C_7^2$, the join of a clique and the square of a
seven-cycle, $(\nu,L,J,H)(G_1)=(5,7,7,17/3)$ and
$H(G_2)/\nu(G_2)=29/24$.
\end{theorem}

To state the last theorem, call a four-clique a \emph{tetrahedron} and a
triangle of a clique a \emph{face}. An \emph{owner} of $Q$ is a member
of $\PP$ containing $Q$. Call $Q$ \emph{mixed} if for two distinct
owners a face of $Q$ has a common neighbor outside their union
(Figure~\ref{fig:graphs}, right). Geometrically, a mixed tetrahedron is
one where two five-cliques sharing a $K_4$ compete on a common face with
a third clique outside their union. For each owner $P$, let $e(P,Q)$
count its faces through the vertex of $P\setminus Q$ that have a common
neighbor outside $P$. Put
\[
 b_Q=\max_{\substack{P\text{ owns }Q\\e(P,Q)\ge1}}
 \min\bigl(2,\ |\{P'\ne P:P'\text{ owns }Q,\ e(P',Q)\ge2\}|\bigr),
\]
with empty maximum zero. The definition uses only $G$ and the selection.

\begin{theorem}[Mixed overlaps]\label{th:mix}
Suppose that for every mixed $Q$, no owner of $Q$ shares a different
tetrahedron with any other member of $\PP$. Then
\begin{equation}\label{eq:overlap}
                \tau\le 2J_{\PP}+\frac1{12}\sum_{Q\ {\rm mixed}} b_Q .
\end{equation}
There is an eight-vertex graph for which every optimal dual of $J$
has positive prices on two owners of a mixed tetrahedron and on a
third clique meeting both in the same face.
\end{theorem}

When all five-cliques are selected the correction vanishes, under the
stated hypothesis, if at each mixed tetrahedron at most one owner has
positive count or all counts are at most one. For arbitrary graphs one
can also omit $m$ rows to obtain a permitted selection. Each omitted
five-clique has mass at most $5/2$ by summing its five tetrahedron rows.
Trim its excess over two, doing this successively. Thus
$2J_{\PP}\le 2J+m$. By Kandasamy's bound $\tau\le2\nu$ for maximum
degree at most ten \cite{kandasamy}, $\tau\le2J$ (and indeed $\tau\le2H$)
already holds for all graphs on at most eleven vertices; Section~\ref{sec:small}
gives an independent balanced-cut verification on all mixed graphs of
order nine alongside the optimal-face dual obstruction. The unrestricted
inequality $\tau\le2J$ remains open here.

\subsection{Context and proof guide}
Chapuy, DeVos, McDonald, Mohar and Scheide \cite{chapuy} sharpened the
ordinary fractional covering bound by a term of order $\sqrt{\nu^*}$.
The four-clique constraints change the parameter itself. For instance
the difference $\nu^*-L$ grows linearly on disjoint copies of $K_4$.
In the matching hypergraph whose vertices are graph edges and whose
hyperedges are triangles, $L$ is precisely the intersecting-family
relaxation (Lemma~\ref{lem:family}, whose triangle dichotomy appears
in Chalermsook, Khuller, Sukprasert and Uniyal \cite{chalermsook}).
Theorem~4.1 of Chan and Lau \cite{chan} gives factor two for this
relaxation in rank three. The geometry of graph triangles will let us
go below $8/5$.

For the integral ratio $\tau/\nu$, Haxell \cite{hax} proved $66/23$,
and Kandasamy \cite{kandasamy} recently proved $\tau\le2\nu$ for
maximum degree at most ten (covering all graphs through eleven
vertices). The 2026 preprints of Yi \cite{yi}, Wang \cite{wang} and
Vuong \cite{vuong} give $63/22$ (with a slightly sharper irrational
version), $165/59$ and $8/3$, respectively. Wang reports a Lean~4
formalization. An unrefereed December 2026 preprint of Shi \cite{shi}
proposes $49/20$ with a further square-root saving. We use none of
these integral bounds.
Even composing Theorems~\ref{th:L} and~\ref{th:gap} gives only
$3.198\nu$ for the cover. The two separate inequalities measure how much
local constraints improve packing and how much they cost in covering.

Sections~\ref{sec:four} and~\ref{sec:odd} prove the first two theorems.
Section~\ref{sec:books} gives the elementary packing argument and the
examples. Sections~\ref{sec:move} and~\ref{sec:rates} prove the sharper
bounds, with the longer exchange checks in Appendix~\ref{sec:enum}.
Sections~\ref{sec:five} and~\ref{sec:small} return to covering.
Section~\ref{sec:lean} specifies which arguments have been formalized.

\section{Four-cliques and the cost of a cut}\label{sec:four}
We give the common reduction first. In any of the programs, a dual
variable is a nonnegative \emph{price} on a row. Its cost is its price
times its capacity. Each triangle must receive total price at least one
from the rows containing it. Finite LP duality supplies optima on both
sides. A row of positive price is tight, and a triangle of positive
weight receives exactly one. Write $u_e$ for edge prices and
$d_e=1-p_e$ for deficits. In particular $d_e>0$ implies $u_e=0$.

\subsection{Deletion or density}
Induct on the number of edges, starting with a triangle-free graph.
A \emph{purchase} of a nonempty edge set $D$ is funded if, on deleting
$D$, we can cover the surviving triangles by dual prices of cost at most
$Y-|D|/2$, where $Y$ is the optimum before deletion. The purchased edges
together with the inductive cover cost at most $2Y$. Any extra term in
the target bound must be nonincreasing under deletion. We optimize
afresh at each step.

Call an edge \emph{active} if it lies in a triangle. If no purchase works, a second
possibility is to bound the number of active edges. With $A$ their set,
\begin{equation}\label{eq:cut}
          |A|=3Y+\sum_{e\in A}d_e,\qquad \tau\le |A|/2 .
\end{equation}
The identity counts loads. For the inequality, independently color
vertices with two equally probable colors and take the monochromatic
active edges. Every triangle has one. Thus a total deficit of at most
$Y$ suffices.

For $L_{\Q}$ let $w_Q$ denote the price of $Q$. On deletion keep the
intact members of $\Q$. Any surviving face of a damaged tetrahedron uses
the edge opposite a chosen deleted edge, so its price can move to that
opposite edge. If no face survives, save the price. The guaranteed saving is
\[
 b(D)=\sum_{e\in D}u_e+\sum_{Q\in\Q:\ D\text{ hits every face of }Q}w_Q .
\]
Before testing purchases, choose an optimal dual minimizing $\sum w_Q$.
This minimum exists by compactness. We may now assume $2b(D)<|D|$
for all nonempty $D$. In particular $u_e<1/2$.

\begin{lemma}\label{lem:normal}
Each face is in at most two positive tetrahedra. Each active edge of
price zero is in at least three positive tetrahedra.
\end{lemma}
\begin{proof}
If three positive tetrahedra contain $T$, reduce their prices by
$\epsilon>0$ small and raise each edge price of $T$ by $\epsilon$.
Every other affected face is in just one of the three and uses an edge
of $T$. The cost is unchanged and the secondary objective drops.

For $u_{ab}=0$, make a graph on the common neighbors of $a,b$ by
putting in $cd$ for every positive $abcd$. There is no isolated $c$,
since $u_{ac}+u_{bc}<1$. If a component has bipartition $I,J$, take
\[
 D_1=\{ac:c\in I\}\cup\{bc:c\in J\},\qquad
 D_2=\{bc:c\in I\}\cup\{ac:c\in J\}.
\]
Each kills every row of the component by an opposite pair. Summing the
constraints on $abc$ over the component gives
$b(D_1)+b(D_2)\ge |I|+|J|$, since every row price occurs twice.
One purchase is funded. Thus every component contains an odd cycle,
and activity guarantees at least one component.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:L}]
On every face $T$ of a positive tetrahedron we have
\begin{equation}\label{eq:face}
                   d(T):=\sum_{e\subset T}d_e\le 1-y_T .
\end{equation}
On a face private to one positive tetrahedron, two zero prices would
fund the third edge and its opposite by the triangle constraint.
Hence at most one deficit is positive and its edge carries $y_T$.
On a shared face the two tight rows load its three edges by at least
$3y_T+2(1-y_T)$, giving the same estimate.

Let $q$ count positive tetrahedra. Each deficient active edge occurs in
at least six row--face incidences by Lemma~\ref{lem:normal}. Therefore
\[
 6\sum_{e\in A}d_e\le
 \sum_{Q:w_Q>0}\sum_{T\subset Q}d(T)
 \le \sum_{Q:w_Q>0}(4-y(Q))=3q\le6Y .
\]
The last inequality counts each face weight at most twice.
Now apply \eqref{eq:cut}. On $K_4$ an opposite pair covers and a
single edge does not, while $L=1$.
\end{proof}

\section{Odd sets in triangle-free links}\label{sec:odd}
Assume $G$ is $K_4$-free. There are no clique rows, and each link
$G[N(v)]$ is triangle-free. The difficulty with using \eqref{eq:cut}
unchanged is already visible in a pentagon. A matching of size two can
leave an entire unit of deficit on one spoke. We shall occasionally
omit that spoke from the cut cover. The proof below follows the
corner count of the Lean companion, separating the local numerical
estimate from the interaction between different links.

\subsection{Normalizing the links}
A row $R=(v,W)$ has \emph{spokes} $va$ for $a\in W$,
\emph{rim} $G[W]$, price $\lambda_R$ and cost $k\lambda_R$,
where $|W|=2k+1$. Discard singleton rows. A row covers $vab$ if
$a,b\in W$. Choose an optimal dual minimizing total link expenditure,
then maximizing $\sum_R |W|^2\lambda_R$.

\begin{lemma}\label{lem:lam}
At a fixed center the positive sets are laminar. In a positive row
$k\ge2$, all rim degrees are at most $k$, and if $k=2$ the rim is a
pentagon.
\end{lemma}
\begin{proof}
Suppose two positive sets cross. Move a common small price from both.
For odd intersection put it on the union and intersection. The cost
is unchanged, coverage can only increase, and the square sum increases
by the price times twice the product of the two difference sizes
(less one unit of price if a singleton is dropped). For even intersection
pay the two differences and each spoke of the intersection instead.
Each old rim edge still receives its former contribution, or more,
even if both ends lie in the intersection. Total cost is preserved
and link expenditure drops.

A vertex cover of the rim of size at most $k$ would let us replace
the row by those spokes. Thus every independent set has size at most
$k$. Rim neighborhoods are independent. This excludes triples, and
on five vertices the rim must be nonbipartite, hence a chordless
five-cycle.
\end{proof}

On deletion restrict a row to its $h$ surviving spokes. Use the
restricted row if $h$ is odd, and half its price on each surviving
spoke if $h$ is even. This costs at most $\lfloor h/2\rfloor\lambda_R$.
In particular two deleted spokes save $\lambda_R$. In a pentagon,
deleting a spoke and an end edge of the remaining four-vertex rim
path also saves $\lambda_R$, since one spoke covers the remaining
two rim edges. Apply the transfers separately. As before assume all
purchases fail. In particular $u_e<1/2$. We may assume every edge
active, since deleting an inactive edge changes no triangle and the
transfer never increases cost.

\subsection{The marked cut}
Call a maximal positive row at a center a \emph{top row}. Say it
\emph{hosts} each of its spokes. There is at most one host per endpoint
by laminarity. If $d_{ab}>0$, then for every triangle $abc$ some
positive row covering it uses $ab$ as a spoke. Otherwise $u_{ab}=0$
and buying $ac,bc$ saves all the prices in the constraint for $abc$,
since every contributing row is centered at $c$.

Divide each positive deficit equally among its one or two hosts.
Write $D_R$ for the share at a top row. Its internal mass is $k$ by
tightness, so the internal spoke loads sum to $2k$ and
\[
                    D_R\le\sum_{a\in W} d_{va}\le1 .
\]
When $k\le4$, mark every deficient spoke with this row as its unique
host. For a mark $va$ all incident triangles are in $R$, by the
preceding purchase test. Write $j_a$ for their number, the rim
degree of $a$. Put
\[
 S_R=\sum_{va\ {\rm marked\ at}\ R} d_{va},\qquad
 s_R=\sum_{va\ {\rm marked\ at}\ R}2^{-j_a-1}.
\]
For $k\le4$ we have $2D_R\le1+S_R$.

\begin{lemma}\label{lem:mark}
The marked cut gives $\tau\le |E(G)|/2-\sum_R s_R$.
\end{lemma}
\begin{proof}
No triangle has three marks. If $va$ in $vab$ is marked at $v$, then
$vb$ is hosted there, so a mark on $vb$ must also be at $v$. A mark
on $ab$ would force another host for $va$ or $vb$. Now omit a marked
edge whenever all triangles through it have all three vertices of one
color. Any triangle affected by an omission has all three edges
monochromatic and retains an unmarked edge. The endpoints and $j_a$
common neighbors agree in color with probability $2^{-j_a-1}$.
\end{proof}

A \emph{corner} is a triangle with one distinguished vertex. It belongs
to the unique top row at that vertex covering the triangle, if one
exists. Assign a missing corner credit 8 per unit of triangle weight.
Each top row has budget
\begin{equation}\label{eq:budget}
                    B_R=8(k-3D_R+6s_R).
\end{equation}
Row budgets plus weighted missing credits sum to
$8(3H-3\sum_R D_R+6\sum_Rs_R)$, since every triangle has three corners.
By Lemma~\ref{lem:mark} and \eqref{eq:cut}, it suffices to distribute
at most these budgets so that every positive triangle has nonnegative
total credit. Think of each positive triangle as collecting credit
across its three vertex corners: each top row $R$ distributes credits
totaling at most $B_R$, missing corners contribute $8$, and we need
every positive triangle's three corner credits to sum to at least zero.

\subsection{Pricing a corner}
A covered corner at $i$ of $T=ijk$ is \emph{full} if every positive row
at $i$ containing either $j$ or $k$ contains both. Flag a full corner
when a mark $ia$ of its top row, $a\notin T$, has $a$ adjacent to a
rim endpoint, say $j$. Say the flag \emph{points to} $j$ via $a$.
By $K_4$-freeness, $a$ cannot be adjacent to both $j$ and $k$; if
several marks at $i$ flag the same corner, choose one witness. Give an
unflagged full corner 2, and an unflagged nonfull corner 3 for
$k_R=(|W|-1)/2\le4$ or 4 for $k_R\ge5$.

Most flags receive zero. The only exception is a pentagon with exactly
one mark, called a $P$-row in this section. In rim order $a,b,x,y,c$
with mark $va$, its flags are precisely $vbx$ and $vyc$. Both have
weight at least $d=d_{va}>0$. Indeed the two rim edges at $a$ carry
$1-d$ in total, and the edge $xy$ together with either flagged edge
carries at most one. The row has mass two.

Initially give both flags $-1$. Call a positive triangle with three
flags a \emph{triple of flags}. If one of the two flags lies in such
a triple, give it zero and give the other $-2$ instead. Call the latter
a \emph{destination}. We prove shortly that both cannot lie in triples.

\begin{lemma}[Row estimate]\label{lem:row}
Provided the stated adjustment is well-defined, the sum $C_R$ of
corner credits weighted by $y_T$ in $R$ is at most $B_R$.
\end{lemma}
\begin{proof}
A minimal positive subset of $W$ gives at least two units of full
mass by laminarity and tightness. Consequently $C_R\le 3k-2$ for
$k\le4$ and $C_R\le4k-4$ otherwise. The latter fits $8(k-3)$ for
$k\ge5$. For $k\le4$ the budget satisfies
\begin{equation}\label{eq:smallbudget}
              B_R\ge8k-12-12S_R+48s_R .
\end{equation}
This suffices without marks. For a $P$-row each flag has weight
in $[d,1]$. The initial bill is at most $4-6d$, and the adjustment
increases it by at most $1-d$. Thus $C_R\le5-7d\le10-12d\le B_R$.

For the remaining rows consider one mark $va$. The internal spoke
loads at the $j_a$ neighbors of $a$ total at least $j_a-(1-d_{va})$,
since the total internal shortfall is one. These neighbors are
independent. For each rim edge, its corner credit plus twice the
number of its endpoints neighboring $a$ is at most
\[
             5-3\ind_{\{\text{corner full}\}}+2\ind_{\{\text{rim edge contains }a\}}.
\]
Indeed a full corner touching such a neighbor and avoiding $a$
is flagged. Summing gives
$C_R\le5k-6-2j_a+4(1-d_{va})$.
Since $2j+48\cdot2^{-j-1}\ge9$ for $0\le j\le4$, summing over the
$m$ marks yields
\[
                 m(C_R-5k+11)+4S_R\le48s_R .
\]
For $m=1$, $k\ge3$, the difference between \eqref{eq:smallbudget}
and this upper bound is $3k-1-8S_R\ge0$. For $(k,m)=(3,2)$ the
difference is $8-10S_R+24s_R\ge0$, since $s_R\ge2/16$.
In all remaining cases use $B_R\ge8(k-3)+48m/2^{k+1}$.
For $k=2,3,4$ the respective minimum $m$ is $2,3,2$, giving
$4,9,11$, each at least $3k-2$.
\end{proof}

\subsection{Why the other flag can pay}
Fix a positive triangle $T=ijk$. Let $l_i(U)$ be the sum of prices at
$i$ covering $U$, and abbreviate $l_i(T)$ to $l_i$. Tightness gives
\begin{equation}\label{eq:tight}
             l_i+l_j+l_k+u_{ij}+u_{ik}+u_{jk}=1 .
\end{equation}
If $i$ points to $j$ via $a$, then $u_{ia}=0$, no row at $a$ hosts
$ai$, and fullness at $i$ gives the side inequality
\begin{equation}\label{eq:side}
             1\le l_i+u_{ij}+u_{ja}+l_j(ija).
\end{equation}
When $j$ is full, $l_j(ija)\le l_j$, so
\begin{equation}\label{eq:low}
             l_k+u_{ik}+u_{jk}\le u_{ja}<1/2 .
\end{equation}

\begin{lemma}\label{lem:dest}
A full corner cannot be the target of two flags. In a $P$-row at most
one flag belongs to a triple of flags. Each positive triangle has
nonnegative adjusted credit.
\end{lemma}
\begin{proof}
If $i,k$ point to a full $j$ via $a,c$, then $a\ne c$ since $G$
has no tetrahedron. Buying $ja,jc$ saves their prices and at least
$l_j(ija)+l_j(kjc)-l_j$ in common row prices. By the two side
inequalities and \eqref{eq:tight} this saves at least $1+u_{ik}$,
a contradiction. Thus three flags point cyclically.

Suppose in such a cycle $i$ points to $j$ via $a$ and $j$ points to
$k$, with a $P$-row at $j$. Applying \eqref{eq:low} opposite $i$ and
using \eqref{eq:side} gives
\[
             l_j(ija)+u_{ja}\ge1-l_i-u_{ij}>1/2 .
\]
Thus the pentagon at $j$ contains $a$. Its order is
$a,i,k,b,y$, where $jb$ is its mark. The other flag, on $jay$,
points to $y$. Its row price at $j$ is unchanged, since a positive
pentagon contains no smaller positive set. Hence on $jay$ the price
at $j$ plus $u_{ja}$ exceeds $1/2$. This rules out a cycle there by
\eqref{eq:low} opposite $j$, so the adjustment is well-defined.

For clarity relabel the destination triangle $jay$ as $ijk$, identifying
the old $(j,y,a)$ with the new $(i,j,k)$, so its destination at $i$
points to $j$. The preceding pentagon description gives
\begin{equation}\label{eq:high}
                        l_i+u_{ik}>1/2 .
\end{equation}
In its rim (in order $k,i_{\mathrm{old}},k_{\mathrm{old}},b,j$), the
neighbor $b$ of $j$ other than $k$ is the marked tip, so the spoke to
that neighbor has price zero. The neighbor $i_{\mathrm{old}}$ of $k$
other than $j$ is the preceding flag's source, whose edge to $k$ was
marked there. In particular $k$ does not host that edge.

If some corner is missing, its 8 covers all demands. Otherwise all
three $l$'s are positive. We record three restrictions on a second flag.
\begin{itemize}
\item A return from $j$ to $i$ via $x$ would require $l_i(ijx)>0$,
since \eqref{eq:tight} and \eqref{eq:high} give $l_j+u_{ij}<1/2$.
Then $x$ is the marked tip just described. This gives $u_{ix}=0$,
contradicting \eqref{eq:low} opposite $k$.
\item If $j$ is full, a flag from $k$ to $i$ likewise requires a
positive row at $i$ on its side triangle, by \eqref{eq:low} opposite
$k$. Its tip must be the other neighbor of $k$, whose edge to $k$
cannot be marked at $k$.
\item A flag from $j$ to a full $k$ contradicts \eqref{eq:high}
by \eqref{eq:low} opposite $i$.
\end{itemize}
Together with the common-target exclusion these rule out a second
flag when all corners are full. One destination and one ordinary
flag cost at most three, covered by the remaining nonfull corner.

Finally suppose two flags are destinations. They cannot point at
each other by the return exclusion. If one points to the other and
the second to the remaining vertex, the two high sums in
\eqref{eq:high} use distinct prices and exceed \eqref{eq:tight}.
Thus both point to the remaining vertex, say $j$. The side inequality
for $i$ requires a row at $j$ containing $i$ but omitting $k$,
since otherwise \eqref{eq:low} contradicts the high sum at $k$.
Symmetrically a row contains $k$ but omits $i$. They are disjoint by
laminarity and both lie in the top row at $j$. Since each positive row
has size at least five (Lemma~\ref{lem:lam}), the top row's rim at $j$
has at least ten vertices (hence $k_R\ge5$), so this nonfull corner
pays four. This covers both demands.
Without destinations, two negative flags cost at most two, and a
triple of flags costs zero.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:H}]
By Lemmas~\ref{lem:row} and~\ref{lem:dest}, the budgets and missing
credits have nonnegative total. Thus $\sum_R D_R-2\sum_Rs_R\le H$.
Substitution in the marked cut proves the result.
\end{proof}

\section{Packing by exchanges}\label{sec:books}
We turn to the other side of the hierarchy. An exchange replaces
members of a maximum packing by edge-disjoint triangles using only
released edges and edges outside the packing. An exchange gaining
one triangle is impossible. Even an exchange preserving the size can
give information about the fractional weights.

\subsection{Private triangles}
Fix an $L$-feasible $y$ and a maximum packing $\M$ of size $n=\nu$.
Call its edges \emph{packed} and all remaining edges \emph{free}.
Here two triangles \emph{meet} if they share an edge. Every triangle
outside $\M$ has one, two or three packed edges, necessarily from
distinct members (as in \cite[Section~2.1]{chalermsook}). Call it a
\emph{private choice}, a \emph{double} or a \emph{triple}, respectively.
Count choices even of weight zero.
At $A\in\M$ write $z=y_A$ and let $a$ be the total weight of its
private choices. Write $t_3$ for total triple weight and $s$ for
$\sum_{e\ {\rm packed}}(1-p_e)$. Counting the packed loads gives
\begin{equation}\label{eq:identity}
                 2Y=3n+\sum_{A\in\M}(a-z)-t_3-s .
\end{equation}
Indeed, in $2Y$ minus the load sum a private choice contributes once,
a member and a triple contribute negatively once, and doubles cancel.

\begin{lemma}\label{lem:family}
Every pairwise edge-intersecting family of triangles has total weight
at most one. At a member $A$, either all private choices use one
edge of $A$, or they are the three other faces of a tetrahedron
\textup{(cf.~\cite[Claim~22]{chalermsook})}. In particular $z+a\le1$.
\end{lemma}
\begin{proof}
Take $abc$ in the family. If two others use different edges, say
$abd,acx$, they need $d=x$ to meet. Any further triangle meeting all
three lies on the same four vertices. This proves the weight bound
by an edge or a tetrahedron row. Two private choices missing one
another could replace $A$. In the tetrahedral case all three spokes
to $d$ are free, so $bcd$ is private too.
\end{proof}

Call a family on one edge a \emph{book}, the common edge its
\emph{spine}, the private triangles its \emph{pages}, and their
outside vertices their \emph{tips}. The other two edges of the member
are its \emph{gates}. For now choose $\M$ of greatest total weight
among maximum packings. Then each private weight is at most $z$,
by exchanging one member.

\subsection{A first bound without computation}
Call a book with at least four pages large. A double using a large
gate gives an incoming contact on its other packed edge.
\begin{lemma}\label{lem:large}
At most two edges of a member receive such contacts. At a member with
at least two private choices, a contact is possible only on a book
spine.
\end{lemma}
\begin{proof}
If a private choice at the receiver misses the double, insert both.
Their three free edges spoil at most three pages at the large sender,
so a fourth gives an augmentation. Thus the contact must meet all
choices. A free edge can spoil at most one page of a book. In the
tetrahedral case the double uses at most one edge of that tetrahedron,
as its other packed edge lies outside. Some private face would survive.

Consider contacts on different receiver edges from distinct sources
with different free edges. These doubles are disjoint. Write one as
$ijx$ with $ij$ in the receiver, $ix$ a gate of $ixa$ and $jx$ free.
Together the two doubles spoil at most one page of $ixa$. Indeed, if
$jx$ spoils one then the spine must be $xa$, since $jx$ misses $ia$.
Thus $xj,aj$ are free. To spoil a different page the second free
edge must join $x$ or $a$ to the third receiver vertex. Its gate
would then join that same endpoint to $i$ or $j$, impossible since
those edges are packed in $ixa$ or free. The same holds at the other
source. Each retains at least three pages, so choose one at each
disjointly, gaining one.

Thus contacts on different edges from distinct sources have the same
free edge. If all three edges receive contacts, one source cannot
supply all three, since it shares at most one vertex with the receiver.
Three distinct sources would require a free edge incident with all
three edges at a common receiver vertex. If two sources coincide,
their free edges have different receiver endpoints, and cannot both
equal the third.
\end{proof}

\begin{proposition}\label{prop:easy}
For the chosen packing, $8Y+t_3+3s\le14\nu$. In particular $4L\le7\nu$.
\end{proposition}
\begin{proof}
Give the three edges of each member the following rates and give
each private choice a supplement $b$. Use the first rate on the spine in the
first two lines and on an edge without incoming contact in the last line.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Member & Rates & $b$\\
\midrule
Large book & $8,3,3$ & 0\\
Two or three choices, contact on spine & $5,4,4$ & 3\\
Two or three choices, no contact & $4,4,4$ & 4\\
At most one choice & $4,5,5$ & 4\\
\bottomrule
\end{tabular}
\end{center}
Write $P$ for the sum of rates. Charge each nonmember the rates
on its packed edges plus any supplement, and each member exactly 8,
all per unit weight. Every double receives at least 8 by
Lemma~\ref{lem:large}, every triple at least 9, and every private
choice at least 8. Including three times unused capacity, the cost
at a member is at most $P+ba+(8-P)z\le14$. In the middle lines
use $a\le\min(3z,1-z)$, splitting at $z=1/4$, and in the last
use $a\le z$. Summing proves the claim.
\end{proof}

\subsection{Three instructive graphs}
The wheel $W_5=K_1\vee C_5$ has $\nu=H=2$, by a matching and the
hub row. Half a unit on each triangle gives $L=J=\nu^*=5/2$ by
the spoke capacities. It takes three edges to hit all five triangles.
In contrast, on $C_7^2$ the seven consecutive triples have half
weights feasible even for $H$ (each link is a path on four vertices).
Each cycle edge meets two triangles, so $H=\nu^*=7/2$ and $\tau=4$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
 dot/.style={circle,fill=ink,inner sep=1.75pt},every node/.style={font=\small}]
\begin{scope}
\foreach \i in {0,...,4}{\coordinate (a\i) at (90-72*\i:1.32);}
\foreach \i in {0,...,4}{\draw[ink!75] (0,0)--(a\i);}
\draw[sea,line width=1.2pt] (a0)--(a1)--(a2)--(a3)--(a4)--cycle;
\foreach \i in {0,...,4}{\node[dot] at (a\i) {};}
\node[dot,fill=clay] at (0,0){};
\node at (0,-1.84) {$W_5$};
\end{scope}
\begin{scope}[xshift=4.5cm]
\foreach \i in {0,...,6}{\coordinate (c\i) at (90-360/7*\i:1.38);}
\foreach \i in {0,...,6}{\draw[clay!75] (0,0)--(c\i);}
\draw[blueink!75] (c0)--(c2)--(c4)--(c6)--(c1)--(c3)--(c5)--cycle;
\draw[sea,thick] (c0)--(c1)--(c2)--(c3)--(c4)--(c5)--(c6)--cycle;
\foreach \i in {0,...,6}{\node[dot] at (c\i) {};}
\node[dot,fill=clay] at (0,0){};
\node at (0,-1.84) {$K_1\vee C_7^2$};
\end{scope}
\begin{scope}[xshift=9.25cm]
\coordinate (m1) at (-1,-.38);
\coordinate (m3) at (0,1.39);
\coordinate (m4) at (1,-.38);
\coordinate (m2) at (0,.47);
\coordinate (m0) at (-2.1,1.02);
\coordinate (m5) at (2.1,1.02);
\coordinate (m6) at (0,-1.34);
\fill[sea!9] (m1)--(m3)--(m4)--cycle;
\foreach \i in {1,2,3,4}{\draw[blueink!80] (m0)--(m\i)--(m5);}
\foreach \i in {1,4}{\draw[clay,dashed,thick] (m6)--(m\i);}
\draw[clay,dashed,thick] (m6).. controls (.62,-.50) and (.62,.23) ..(m3);
\draw[sea,line width=1.1pt] (m1)--(m3)--(m4)--cycle;
\foreach \i in {1,3,4}{\draw[ink,thick] (m2)--(m\i);}
\foreach \i in {0,...,6}{\node[circle,draw=ink,fill=white,inner sep=1.45pt,
 minimum size=12pt,font=\scriptsize] at (m\i) {\i};}
\node at (0,-1.84) {$01234,\ 12345,\ 1346$};
\end{scope}
\end{tikzpicture}
\caption{The wheel loses half a unit to one link row. The cone attains
$L/\nu=7/5$. At right the shaded face $134$ has an outside neighbor
$6$ (dashed edges), making $1234$ mixed. Only the edges of the three
displayed cliques are present.}
\label{fig:graphs}
\end{figure}

For $G_1,G_2$ label the rim cyclically from 0 through 6 and the hubs
7 and, when present, 8. Packings of sizes five and eight are
\[
 \begin{array}{ll}
 G_1:&457,\ 234,\ 167,\ 056,\ 027,\\
 G_2:&568,\ 457,\ 248,\ 167,\ 378,\ 123,\ 027,\ 018 .
 \end{array}
\]
In $G_1$ the degree bound gives $3\nu\le\sum_v\lfloor\deg(v)/2\rfloor=17$.
In $G_2$ nine triangles would leave two of its 29 edges unused, impossible
since every degree is even. On $G_1$ place half a unit on each rim
triangle and each triangle over a rim chord. Each edge has load one,
each tetrahedron has mass one, and there is no five-clique. Thus
$L=J=7$ by the edge count.

Here is a short symmetric certificate for both link optima. Entries are
numerators with denominator 42. The middle two columns describe
triangles with exactly one hub.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
& Rim triple & Cycle edge & Chord & Two hubs & $42Y$\\
\midrule
$G_1$ &16&2&16&--&238\\
$G_2$ &16&5&13&6&406\\
\bottomrule
\end{tabular}
\end{center}
The maximum edge loads are 36 and 42 in these units, respectively,
and the tetrahedron maxima are 36 and 39. Each five-clique of $G_2$
has mass 80.
For odd sets of sizes $3,5$ at a rim vertex the maxima are $34,84$
in both graphs. At a hub, sizes $3,5,7$ give $32,70,126$ and
$26,68,126$, respectively. These small counts follow by summing over
subsets of the at most eight neighbors. The full link at each vertex
has mass at most $\lfloor\deg(v)/2\rfloor$, also for even degrees by
summing spoke capacities. Adding proves $3H\le17,29$, respectively,
with equality in both graphs. This proves the lower endpoints of
Figure~\ref{fig:chain}.

\section{When a receiver can send again}\label{sec:move}
For the sharper bound choose a maximum packing whose \emph{decreasing
list} of weights is lexicographically greatest. In any equal-size
exchange no inserted triangle outweighs the largest removed triangle.
The earlier private bounds still hold. In \eqref{eq:identity} the
quantity to control is $a-z$. It can approach one at a large book,
but then almost the entire capacity on each gate is available. We
transfer part of that excess along doubles. The important step is that
several incoming doubles can play the same role as private choices
and justify a further transfer.

\newpage
\subsection{First transfers}
Classify members with at least two private choices by their available exchanges.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Type & Choices & Gates\\
\midrule
$F$ & At least four pages & Both nonspine edges\\
$X$ & Three pages, or three private tetrahedron faces &
Nonspine edges, or all three\\
$W$ & Two pages & Both nonspine edges\\
\bottomrule
\end{tabular}
\end{center}
Call $F,X$ \emph{strong}. A sender directs each double using a gate
toward the member owning its other packed edge, subject to one exception.
Two $W$ books are \emph{partners} if the tips of each are the spine
endpoints of the other. The partner is unique by ownership of a packed
edge. When partners share a vertex, their union with the four free
cross edges is a $K_5$ (the same reciprocal $K_5$ pair appears in
Vuong's proof of \cite[Lemma~6.1]{vuong}, where gates are restored to
build an integral cover). Here we instead suppress both directions of
all their internal doubles, call them an \emph{excluded pair}, isolate
them against external arrivals (Lemma~\ref{lem:isolate}), and use the
five-clique inequality in their joint charge estimate. Write $p$ for
the number of these pairs.

\begin{lemma}[First exchanges]\label{lem:first}
Every remaining arrival meets all private choices of its receiver.
Two arrivals at one receiver meet if either is strong. Disjoint $W$
arrivals must come from partners, in the following configuration up
to relabeling and interchange of sources.
\begin{equation}\label{eq:W}
 \begin{array}{c|ccc}
 &\text{sender}&\text{spine}&\text{double into }034\\ \hline
 &012&12&013\\
 &356&36&345
 \end{array}
 \qquad 13,16,23,26,45\text{ free}.
\end{equation}
All arrivals at books with at least two pages use the spine. No arrival
enters a tetrahedral $X$.
\end{lemma}
\begin{proof}
A disjoint choice and the arriving double would give three for two
if the sender retains a page avoiding both. Likewise two disjoint
arrivals and a disjoint page at each of two sources give four for three.
Appendix~\ref{app:first} verifies the exceptional configurations when
these choices fail, by testing all exchanges in their union. For the
first test only the reciprocal books on a $K_5$ survive, and for the
second only \eqref{eq:W} survives after the exclusion. The spine and
tetrahedron conclusions follow as in Lemma~\ref{lem:large}.
\end{proof}

\subsection{Promotion}
At a member with at most one private choice, let $k$ count strong
arrivals and $f$ count those from $F$. Promote it to type $R$ when
\begin{equation}\label{eq:promote}
       k\ge4\quad\text{or}\quad
       f\ge2\ \text{and there is a private choice}.
\end{equation}
Its \emph{options} are the strong arrivals and the private choice if
present. By Lemma~\ref{lem:first} they meet pairwise. Three doubles
cannot be the three other faces of a tetrahedron on the receiver.
Each pair of outside spokes would have to contain exactly one packed
edge, impossible. We refer to this observation as \emph{spoke parity}.

Usually all options use one spine, with distinct tips. Send on its
other two edges. The only other case has member $012$, private face
$01x$ and two $F$ arrivals $02x,12x$. The spoke $2x$ is packed, so
both come from the same $F$ supplier; because every strong arrival
meets all three other faces of $012x$, no third strong arrival exists,
giving $k=f=2$. Send only on $01$. Call $R$ high if $f\ge7$, middle if
$3\le f\le6$, and low otherwise; in particular, a tetrahedral promotion
is always low.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 box/.style={draw=ink!55,rounded corners=2pt,fill=ink!3,
 align=center,minimum width=2.6cm,minimum height=.68cm},
 flow/.style={->,line width=.85pt,sea}]
\node[box] (F) at (0,1.02) {$F$\quad $q(t)$};
\node[box] (X) at (0,0) {$X$\quad $\min(c,q(t))$};
\node[box] (W) at (0,-1.12) {$W$\quad $w$};
\node[box,fill=sea!5,draw=sea,minimum height=1.35cm] (R) at (5.60,.52)
 {Promote to $R$ if $k\ge4$\\or if $f\ge2$ and a\\private choice exists};
\node[box,minimum height=1.35cm] (next) at (10.93,.52)
 {Next member\\receives $w,r$ or $\ell$\\per unit};
\draw[flow] (F.east)--node[above,font=\footnotesize] {adds to $f,k$} ([yshift=.42cm]R.west);
\draw[flow] (X.east)--node[below,font=\footnotesize] {adds to $k$} ([yshift=-.42cm]R.west);
\draw[flow] (R.east)--node[above,font=\footnotesize] {gate} (next.west);
\draw[->,clay,line width=.8pt] (W.east)--(3.55,-1.12);
\node[anchor=west,text=clay,font=\footnotesize] at (3.66,-1.12)
 {sends charge but never counts toward promotion};
\end{tikzpicture}
\caption{The two stages of transfer. In stage~1, $F,X,W$ all send charge
directly (with excluded pairs suppressing internal doubles), while only
$F$ and $X$ count toward promoting a receiver to $R$ for stage~2. A
promoted member sends at rate $w$, $r$ or $\ell$ according as it is
high, middle or low. Promotion is tested only once.}
\label{fig:move}
\end{figure}

\begin{lemma}[Promoted exchanges]\label{lem:prom}
An $R$ arrival meets every private choice and every strong arrival
at its receiver. A middle or high $R$ arrival also meets every $W$
arrival there. A high $R$ arrival meets every middle or high $R$ arrival.
\end{lemma}
\begin{proof}
The exchange now requires an option at the promoted sender. When that
option is itself a double, release its supplier and insert a private
choice there. Appendix~\ref{app:one} checks that disjointness from a
private choice or strong arrival would leave too few options for
\eqref{eq:promote}. The same check with a two-page supplier rules out
disjointness from $W$ when $f\ge3$. Appendix~\ref{app:two} treats two
promoted senders. Once a choice is made at the first, at most six
$F$ tips can fail at the second.
\end{proof}

Because options are strong or private, Lemmas~\ref{lem:first} and
\ref{lem:prom} imply that every arrival (including $W$ and low $R$)
meets all options. Every arrival at a promoted book therefore uses its
spine, since it meets options with at least two distinct tips. At a
promoted tetrahedron the options already exhaust the other faces. In
particular no double is sent twice, and the tetrahedral promotion
receives just its two $F$ arrivals.

\begin{lemma}[Isolation of an excluded pair]\label{lem:isolate}
No outside sender enters an excluded pair.
\end{lemma}
\begin{proof}
All edges of its five-clique $P$ are free or packed in the pair. An
outside member therefore has at most one vertex in $P$. Suppose $abx$
arrives with $ab$ in $P$, gate $ax$ and free edge $bx$. If the sender
has a private choice avoiding $abx$, it uses at most one further edge
of $P$. Two edge-disjoint triangles remain in $P$ avoiding any two
prescribed edges. Indeed for forbidden edges $01,02$ take $034,123$,
and for $01,23$ take $024,134$. This gives four for three. An avoiding
choice always exists for $F,X,W$ by the book or tetrahedron description.

For a promoted book $axr$, both $x,r$ lie outside $P$. On spine $ar$
no option hits $bx$ and at most two use a free clique edge, since
the free edges of $P$ form a four-cycle. On spine $xr$ no option uses
a clique edge and at most one hits $bx$. Choose a surviving option.
If private we are done. Otherwise write it as $uvt$, with spine $uv$,
supplier gate $ut$ and free edge $vt$. Both members packing edges
of $P$ have type $W$, so the strong gate $ut$ is outside $P$.
A book supplier can avoid $bx,vt$ with three pages. For a tetrahedral
supplier, $v$ lies outside its tetrahedron because $uv$ is packed at
the promoted member. Likewise $x=u$ or $x$ lies outside, using $ux$
when $x\ne u$. Thus $vt$ spoils no spoke and $bx$ cannot be the spoke
opposite $ut$. A private face avoiding the gate survives. This extra
choice uses at most one clique edge, as required.

For a promoted tetrahedron use labels $012$ sending $013$ to $034$
and private face $01t$. Use option $12t$ with free edge $1t$.
It misses $13$ since $0t$ is free and $03$ packed. This option uses
no clique edge, and a page at its $F$ supplier avoiding the two free
edges uses at most one. In both promoted cases the extra supplier,
when needed, contributes one replacement as well as one removal.
\end{proof}

\section{The two bounds below eight fifths}\label{sec:rates}
All decimals below are exact rationals. We prove both estimates together.
The constants in the first line work for $L$, those in the second for
$J$. The final column bounds the sum of sending rates at a triple.
\begin{center}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
& $B$ & $h$ & $c$ & $w$ & $r$ & $\ell$ & $\gamma$\\
\midrule
$L$ & .198 & .401 & .202 & .104 & .059 & .017 & .906\\
$J$ & .196 & .402 & .203 & .103 & .061 & .019 & .907\\
\bottomrule
\end{tabular}
\end{center}
At sender weight $t$ put $q(t)=\max\{w,(h-t)/(1-t)\}$ for $t<1$
and $q(1)=w$. The rate $\rho$ is $q(t)$ for $F$, $\min(c,q(t))$
for $X$, $w$ for $W$ or high $R$, $r$ for middle $R$, and $\ell$
for low $R$. Each directed double sends its weight times $\rho$.
Let $I$ be the charge received by a member. Let $g$ be the sum,
over its gates, of sent double weight, triple weight and unused
capacity. At a nonsender put $\rho=g=0$. We seek the local estimate
\begin{equation}\label{eq:local}
                    a-z+I-\rho g\le B .
\end{equation}
For motivation, an $F$ book with $a=1-z$ has no room for incoming
charge and $g=2(1-z)$. Solving \eqref{eq:local} for the rate gives
$(h-z)/(1-z)$, since $2h+B=1$. The floor $w$ handles other contacts.

\subsection{The cost of arrivals}
Write $C=1-z-a$ at a receiver. All arrivals on any one edge together
with the private choices and the receiver form an intersecting family,
so that group of arrivals has mass at most $C$. If two arrivals meet
and both meet every other arrival under consideration, the entire
group under consideration intersects. Indeed two tips on the same
edge force that edge. Two different edges require the same tip,
and spoke parity forbids a third double on the remaining face.

A strong or $W$ arrival of weight $m$ from a sender of weight $t$
satisfies
\[
                  m\le\min\{1-t,\max(z,t)\}.
\]
Use the gate and then exchange the two members for the double and an
avoiding sender choice. Thus a $W$ arrival weighs at most $1/2$ if
$z\le1/2$. We use the following three excess bounds.
\begin{align}
 (\rho-w)m &\le E(z):=\max\{(h-w)z,.031\} &&\text{(strong)},\notag\\
 (\rho-w)m &\le E_X(z):=\max\{(c-w)z,.025\} &&\text{($X$)},\label{eq:excess}\\
 (\rho-c)_+m &\le E_F(z):=\max\{(h-c)z,.0145\} &&\text{($F$)}.\notag
\end{align}
For the $z$ terms use the rate caps. For the $t$ terms,
$t((h-t)/(1-t)-u)\le v$ follows on completing the square from
$(h-u+v)^2\le4(1-u)v$. This holds for $(u,v)=(w,.031),(c,.0145)$
and $(0,.052)$. For $X$ use $(c-w)t$ up to $1/4$ and the decreasing
rational expression with baseline $w$ beyond $1/4$, noting that
$q(1/4)=(4h-1)/3\le c$ so the value at $1/4$ is at most
$(c-w)/4\le.025$.

\begin{lemma}\label{lem:income}
At every member $I\le hC$. At a nonsender, $a-z+I\le B$.
\end{lemma}
\begin{proof}
At a nonsender $a\le z$. In any upper bound $I\le uC+v(z)$ below,
$u<1$, so we may set $a=\min(z,1-z)$ to bound $a-z+I$.
For $z\ge1/2$ the uniform bound then gives at most zero. We detail
the smaller range. All endpoint checks below and in the next lemma
are exact rational substitutions checked by the accompanying verifier.

\smallskip\noindent\emph{No strong arrival.}
Ignore low $R$ temporarily. Distinguish $W$ and high $R$ arrivals,
each of rate $w$. If none occur, restoring low $R$ costs in total
at most $3rC$. With one distinguished arrival the others must meet
it. Outside its edge there is at most one such double, by spoke
parity. Restoring low $R$ gives $(w+r+\ell)C$. With at least two
pairwise meeting distinguished arrivals all non-low arrivals intersect,
so the cost is at most $(w+3\ell)C$. Each coefficient is at most $B$.

The remaining case has disjoint $W$ arrivals. In \eqref{eq:W} the
only possible non-low arrivals lie in
\[
              \{013,023,035\}\quad\text{and}\quad\{345,134\}.
\]
Indeed an arrival meeting both must bridge them via $035$ or $134$.
Any arrival missing one of $013,345$ has type $W$ (by
Lemma~\ref{lem:prom}) and comes from the unique partner of the missed
arrival (by Lemma~\ref{lem:first}). From $012$, gates $01,02$ give
$013,023$ on $03$, whereas $014$ or $024$ would give the augmentation
$014,023,126,345$ or $024,013,126,345$. From $356$, gate $56$ misses
$034$ and gate $35$ gives $345$ or the bridging triangle $035$.
Moreover $023$ and $035$ use the gates $02$ and $35$ of the $W$
partners $012$ and $356$ and therefore have type $W$. If $134$ occurs,
its gate $14$ belongs to neither partner, so neither a $W$ arrival
(Lemma~\ref{lem:first}) nor a middle or high $R$ arrival
(Lemma~\ref{lem:prom}) on $134$ can miss $023$ or $035$, excluding
both. Thus one of the two groups consists of a single $W$ arrival. We
get $I\le(2w+\ell)C\le hC$.
For $z\le1/2$ allowing low arrivals to fill the unused part of the
singleton group gives
$I\le(w+2\ell)C+(w-\ell)/2$, sufficient since
$w+2\ell+(w-\ell)/2\le B$.

\smallskip\noindent\emph{One strong arrival.}
With strong weight $m$ there is at most one double off its edge.
The mass on either edge excluding the strong arrival is at most
$C-m$, by adjoining the strong arrival. Thus
$I\le hm+2w(C-m)\le hC$.
The main edge costs at most $wC+E(z)$. An extra arrival of rate at
most $r$ adds at most $rC$. If high $R$, it meets all non-low
arrivals, which therefore intersect, leaving at most $\ell C$ extra
on the main edge. In these cases it suffices to check
$(w+r)(1-2z)+E(z)\le B$ at $0,1/2$ by convexity.
An extra $W$ adds at most $w/2$. Check $w(1-2z)+E(z)+w/2$ at
$0,1/3$, then use $(h+w)(1-2z)\le(h+w)/3$ up to $1/2$.

\smallskip\noindent\emph{At least two strong arrivals.}
All arrivals intersect, giving $I\le hC$. A nonsender has at most
three strong arrivals, and at most one from $F$ if it has a private
choice. With no choice bound $a-z+I$ by
$-z+w(1-z)+3E(z)$, checking $0,1$. With a choice use
$w(1-2z)+E(z)+2E_X(z)$ on $[0,.26]$ and $h(1-2z)$ up to $1/2$.
These convex bounds are at most $B$ at both ends of each interval.
\end{proof}

\subsection{How much can leave?}
\begin{lemma}\label{lem:out}
Inequality \eqref{eq:local} holds individually outside excluded pairs.
For each excluded pair its two left sides sum to at most $2B$ for
$L$ and $2B-.098$ for $J$.
\end{lemma}
\begin{proof}
For an ordinary sender $g\ge2(1-z)$ since both gates send every
double and bear no private weight. A tetrahedral $X$ has
$g=3(1-z)-a\ge2(1-z)$. A promoted tetrahedron sends on one edge and has
$g=C$. Nonsenders were treated in Lemma~\ref{lem:income}.

\smallskip\noindent\emph{Initial senders and high promotions.}
For $F$, use $I\le hC$ and maximize in $a$ at $1-z$. This gives
$1-2z-2q(z)(1-z)\le B$. The same applies to $X$ when its rate is
$q(z)$. Otherwise take $(j,\rho)=(3,c)$ for $X$, $(2,w)$ for $W$
outside pairs and $(1,w)$ for high $R$. The bound
\[
        a-z+h(1-z-a)-2\rho(1-z),\qquad a=\min(jz,1-z),
\]
is at most $B$ by checking $0,1/(j+1),1$.

\smallskip\noindent\emph{Low and middle promotions.}
For books take $(j,\rho)=(2,\ell),(6,r)$, respectively.
All arrivals intersect and at most $j$ have rate above $c$. Up to
$z=1/(j+2)$ use
\[
                  c(1-2z)+jE_F(z)-2\rho(1-z).
\]
Thereafter use the uniform income bound with $a=\min(z,1-z)$.
Check the two endpoints in the first interval and the breakpoint,
$1/2,1$ in the second. For a promoted tetrahedron both arrivals are
from $F$. Each costs at most $\max(hz,.052)$ by the quadratic with
$u=0$ and $w\min(t,1-t)\le.052$. Up to $z=1/4$ check
$2\max(hz,.052)-\ell(1-2z)$ at the ends, and thereafter check
$a-z+(h-\ell)C$ at $1/4,1/2,1$ with the same maximal $a$.

\smallskip\noindent\emph{Excluded pairs.}
Use $a,z,g$ now for sums over the pair. There is no arrival by
Lemma~\ref{lem:isolate}. The four pages lie in a tetrahedron, so
$a\le1$, and $a\le2z$. If $K$ is an upper bound on the mass of the
five-clique, the suppressed doubles have weight at most $K-z-a$.
Each uses two gates. Hence
\[
              g\ge4-2z-2(K-z-a)=4-2K+2a.
\]
Taking $K=5/2$ gives $a-z-wg\le1/2-w=2B$ for the first line of
rates. Taking $K=2$ gives $1/2-2w=2B-.098$ for the second.
This is the only use of a five-clique inequality in the upper bound.
\end{proof}

\begin{lemma}\label{lem:triple}
The sum of the gate rates on any triple is at most $\gamma$.
\end{lemma}
\begin{proof}
A triple cannot use gates of two $F$ members and a third strong
member. Otherwise insert it with a private choice at each sender.
Designate one $F$ as last. At the third member choose a page with
tip off the last spine, possible with three pages. For a tetrahedral
$X$ the outside tip is automatically off that spine, since its spoke
to the shared triple vertex is free. Choose a face avoiding its gate.
This first choice spoils at most one last page, as spoiling two
would require the tip on the last spine. At the other $F$ avoid this
choice, losing at most two pages. The chosen page spoils at most
two further last pages. A last page survives and the triple uses
no free edges, giving four for three. Thus the sum is at most
$\max(2h+w,h+2c)\le\gamma$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:gap}]
Each sent double is counted once on either side of the transfer.
Consequently
\[
       \sum_A\rho g\le\sum_A I+\gamma t_3+hs .
\]
Sum Lemma~\ref{lem:out} and use \eqref{eq:identity} to obtain
\begin{align}
 Y+.047t_3+.2995s &\le 1.599n &&(L),\label{eq:Lgain}\\
 Y+.0465t_3+.299s+.049p &\le 1.598n &&(J,\ H).\label{eq:Jgain}
\end{align}
Maximizing $Y$ proves the upper bounds. The examples and
Proposition~\ref{prop:easy} complete the theorem.
\end{proof}

\begin{remark}
The second line of rates also works for $L$ with $-.0025p$ in place
of $+.049p$, since then $1/2-w=2B+.005$. For $H$ one can sometimes
certify slack directly. If $W$ is an odd set of packed neighbors of
$v$ and $b_v(W)$ is the mass at $v$ with exactly one further vertex
in $W$, the slack of those spokes is
\[
          |W|-2\sum_{ij\in E(G[W])}y_{vij}-b_v(W)\ge1-b_v(W).
\]
One may sum the positive parts of these lower bounds with nonnegative
coefficients totaling at most one per packed edge across both endpoints.
No positive density of such savings is assumed.
\end{remark}

\section{Covering with overlapping five-cliques}\label{sec:five}
We now prove \eqref{eq:overlap}. A triangle shared by two tetrahedra
in Section~\ref{sec:four} could pay half its weight to each. A pair
of five-cliques sharing a tetrahedron may compete with a third block
for this same weight. We first show that the two owners cannot both
need the larger share. Then we calculate what a single block needs,
and finally add the charges face by face.

\subsection{Deletions and blocks}
Induct as in Section~\ref{sec:four}, retaining only intact selected
five-cliques. Deletion cannot create a mixed witness, an exposure or
a second shared tetrahedron. Each surviving $b_Q$ can only decrease.
Discard inactive edges. In an optimal dual of $J_{\PP}$ minimize total
clique expenditure. Write $u_e,w_Q,z_P$ for the respective prices on
edges, tetrahedra and five-cliques, of unit costs $1,1,2$.

For a damaged five-clique with deleted edge $ab$, pay its price on
each of the two tetrahedra omitting $a$ and $b$, respectively.
Every surviving triangle lies in at least one of them. Apply the
tetrahedron transfer again if necessary. When all surviving triangles
have a common edge, pay just that edge, saving one copy of the price.
When none survive, save both copies. In particular deleting the three
edges of a face saves at least one copy, since the complementary edge
then lies in every survivor. All savings are additive. Assume again
that no purchase is funded, so $u_e<1/2$.

Call the positive five-cliques \emph{blocks}, together with the
positive tetrahedra contained in no positive five-clique. Internal
tetrahedron prices are still included in all calculations. A face is
private to a block if no other block contains it.

\begin{lemma}\label{lem:blocks}
Three blocks through a face $T$ cannot intersect pairwise exactly
in $T$. A private face has at most one zero-price edge.
\end{lemma}
\begin{proof}
For the first assertion reduce each block price by a common small
amount, adding that amount to every edge price of $T$ and to the
complementary edge in each of the five-cliques. Every other affected
face receives a compensating payment. The cost stays fixed and
clique expenditure decreases.

In a tetrahedron use the opposite pair test. In $P=abcde$ suppose
$u_{ab}=u_{ac}=0$ on a private $abc$. Buy $bc,ad,ae,de$.
This kills $P$ and every internal tetrahedron. The constraints on
$abc,ade$ together require two units. Their edge prices are saved,
$z_P$ is saved twice, and no internal tetrahedron appears twice.
Exterior rows contributing to $ade$ save at least one copy because
all three of its edges are deleted. There are no exterior contributions
to $abc$. Hence the purchase is funded.
\end{proof}

\subsection{A purchase across two blocks}
Call a five-clique block \emph{heavy} if it contains a deficient edge
such that \emph{every face of the block through that edge is private}.
Another block may contain the edge alone. This distinction matters in
the local calculation below.

\begin{lemma}\label{lem:heavy}
Two heavy blocks cannot share a tetrahedron.
\end{lemma}
\begin{proof}
Label the blocks $01234$ and $12345$. Neither witnessing edge lies
in $1234$, so up to relabeling they are $01,j5$ with $j=1$ or 2.
Both prices vanish. The three faces through each witnessing edge in
its block give six constraints involving only internal rows, by
face privacy.

If $j=1$ add the six constraints once. For each $i=2,3,4$ take the
alternative purchase
\[
           \{0i,i5\}\cup\{1k:k\in\{2,3,4\}\setminus\{i\}\}.
\]
If $j=2$ weight $012,125$ once and the other four constraints twice.
The four purchase sets are the rows below.
\[
  \begin{array}{ccccc}
  02&03&14&23&45\\
  03&12&14&24&35\\
  04&12&13&23&45\\
  04&13&15&24&35
  \end{array}
\]
In both cases total savings over the alternatives dominate the weighted
constraints coefficient by coefficient. Here is a direct way to check
the small comparison. For each internal edge except the two witnesses
count its occurrences in the purchases. For each tetrahedron count
purchases leaving no face. For each five-clique count two for no
survivor and one for nonempty survivors sharing an edge. In each column
subtract the total multiplicity of tested faces covered by that row.
For $j=1$ all differences are zero. For $j=2$ the only nonzero
differences are $3,4,3$ on $0234,1234,1345$ and 2 on each five-clique
(the verifier checks every labeling). The right sides sum to
6 and 10 respectively, exactly half the total purchase sizes.
One alternative must be funded.
\end{proof}

\subsection{Dividing a deficit among its blocks}
If two blocks meet exactly in $T$, each contributes at least $1-y_T$
on edges of $T$ from its other faces. For a tetrahedron this follows
from tightness. For a five-clique the faces avoiding all three edges
of $T$ contain its complementary pair and have total mass at most one.
The two contributions are distinct, so \eqref{eq:face} holds. It
also holds on private faces by Lemma~\ref{lem:blocks}. Thus on each
tetrahedron block $Q$ it holds everywhere, since another block cannot
contain $Q$. Summing over faces gives
\[
        \frac13\sum_{e\subset Q}d_e\le\frac12 y(Q).
\]
Charge this block one third of each of its deficits.

Each deficient edge belongs to a block, since the two other edge
prices on any incident triangle sum to less than one. If no five-clique
block contains the edge, the bipartite-component argument of
Lemma~\ref{lem:normal} gives at least three tetrahedron blocks on it.
So only edges in five-clique blocks require further payment.

For a five-clique block $P$ put
\begin{align*}
 \A&=\{i\in P:P\setminus\{i\}\text{ lies in another five-clique block}\},\\
 \OO&=\{T\subset P:|T|=3,\ \A\subseteq T,\ T=P\cap B
                       \text{ for another block }B\}.
\end{align*}
The requirement $\A\subseteq T$ removes faces already covered by
shared tetrahedra. For $e\subset P$ an edge, set
\[
 b_e=1+|\A\setminus e|,\qquad s_e=|\{T\in\OO:e\subset T\}|,\qquad
 c_e=\max_{j=0,\ldots,s_e}\frac{3-j}{3(b_e+s_e-j)} .
\]
Charge $P$ the amount $c_ed_e$. To see why this suffices, suppose $e$
belongs to $m$ five-clique and $t$ tetrahedron blocks. Counting $P$
and one neighbor per shared tetrahedron containing $e$ gives $b_e$
distinct five-cliques. Each of the $s_e$ faces supplies a distinct
additional block, say $j$ tetrahedra among them. Thus
$m\ge b_e+s_e-j$ and $t\ge j$. Each five-clique pays at least
$(1-t/3)d_e/m$ when positive. This covers the unpaid balance.

\begin{lemma}[Local five-clique bound]\label{lem:localfive}
For each five-clique block,
\begin{equation}\label{eq:beta}
          \sum_{e\subset P}c_ed_e\le\sum_{T\subset P}\beta_T y_T .
\end{equation}
For $T\supseteq\A$ use $\beta_T=1/2$ on $\OO$ and 1 otherwise.
For $T\not\supseteq\A$ use $1/(1+|\A\setminus T|)$, with the following
reductions when $|\A|=1$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & $|\OO|=0$ & $|\OO|=1$ & $|\OO|\ge2$\\
\midrule
Heavy & 0 & $1/2$ & $1/2$\\
Not heavy & 0 & 0 & $1/6$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
We give the complete finite linear systems for this lemma. The
certificate checks are elementary integer additions once the systems
are specified. Write $P-i=P\setminus\{i\}$. Buying a face and its
complementary edge kills $P$, so $2z_P<2$. Divide all the following
prices by $1-z_P$. Denote the rescaled edge prices by $u_e$, the
rescaled price of $P-i$ by $w_i$, and the sum of rescaled neighboring
five-clique prices through $P-i$ by $v_i$. Let $o_T$ be the sum of
rescaled exterior clique prices meeting $P$ exactly in $T$, including
tetrahedra internal to other blocks. Let $x_e$ be load from triangles
outside $P$. All variables are nonnegative. Use $x(S),u(S)$ for sums
over the edges of $S$.

\smallskip\noindent\emph{Loads and tightness.}
We have $y(P)=2$, $y(P-i)\le1$ with equality if $w_i>0$, and
\[
 d_e+x_e+\sum_{e\subset T\subset P}y_T=1,\qquad u_ed_e=0 .
\]
For $i\in\A$ impose $v_i>0$ and $x(P-i)\ge2-y(P-i)$, using just
one tight neighbor. For $i\notin\A$ omit $v_i$ (interpret as zero).
For a nonheavy block with $|\A|=1$ impose $d_e=0$ if $b_e+s_e=1$.
Indeed $\A\subseteq e$, and a second block containing a face through
$e$ cannot meet $P$ in a shared tetrahedron, which would omit the
vertex of $\A$. It would give a face in $\OO$ through $e$.

\smallskip\noindent\emph{Exterior prices.}
On $\OO$ require $o_T>0$. Wherever $o_T>0$, require
$x(T)\ge1-y_T$ by the complementary-pair argument above. If
$T\supseteq\A$ and $T\notin\OO$, the face is private. Use $o_T=0$,
$d(T)\le1-y_T$ and for every two of its edges at least one deficit zero.
On other faces keep the possible exterior prices even when a neighboring
five-clique already pays on the face.

\smallskip\noindent\emph{Price constraints.}
For $e'=P\setminus T$ put $h_T=o_T+\sum_{i\in e'}v_i$. Require
\begin{align*}
     u(T)+\sum_{i\in e'} w_i+h_T &\ge1
                        &&\text{with equality if }y_T>0,\\
     u(T)+u_{e'}+\sum_{i\in P} w_i+h_T &<2 .
\end{align*}
The second test buys $T$ and $e'$. It kills every internal row and
saves at least one copy on all exterior rows through $T$. Subtract
$2z_P$ from the original threshold before rescaling.

\smallskip\noindent\emph{Excluding a violation.}
Adjoin the strict reverse of \eqref{eq:beta} multiplied by 60 to clear
denominators. Replace each strict inequality by a weak one requiring
the same margin $\delta>0$, possible by finiteness. Write implications
as disjunctions, for example $u_e=0$ or $d_e=0$. Use the columns
\[
                    y,\ d,\ x,\ u,\ w,\ \delta,\ v,\ o
\]
of lengths $10,10,10,10,5,1,5,10$, with lexicographic subset order.
In the accompanying certificate checker, the systems range
over all subsets $\A$ and all subsets $\OO$ of the faces containing
$\A$. For $|\A|=1$ also check the nonheavy variant. There are 1,770
labeled systems, reducing under the 120 permutations to 53 general and
11 additional systems.

Each tree in the accompanying Farkas certificate splits on a
disjunction, taking both branches. A leaf specifies positive integer
multipliers for rows of the form $a\cdot X\le b$ available on that
branch. Their sum has nonnegative left coefficients and nonpositive
right side, with either a positive coefficient of $\delta$ or a
negative right side. This is impossible for $X\ge0$, $\delta>0$. The
replay checks all 2,688 leaves, both children at every split, coverage
of the labeled systems and all 7,680 transports, including stabilizers.
Thus the systems imply \eqref{eq:beta}.
\end{proof}

\subsection{Adding the local bounds}
Fix a face $T$. Represent each five-clique block containing it by its
complementary pair, each tetrahedron block by its complementary
singleton. Singletons are disjoint from all pairs by the definition
of a block. No three objects are pairwise disjoint by
Lemma~\ref{lem:blocks}.

If no pairs touch, there are at most two objects. A lone object uses
at most one unit of the coefficient of $y_T$. For two objects each
uses at most half, since a pair with no touching neighbor has
$\A\subseteq T$ and then $T\in\OO$. If two touching pairs have a
nonmixed shared tetrahedron $Q$, every object is supported on the
three vertices of their union, or there would be an outside common
neighbor of $T$. There are only two or three mutually touching pairs.
The default denominators count them all, so the sum is at most one.

For mixed $Q$ the hypothesis ensures that no owner $P$ shares any other
tetrahedron in $\PP$ (even one omitting $T$), so each positive owner
has $|\A|=1$ with $T\not\supseteq\A$, and its positive owners form a
star of pairs disjoint from all other objects. Any other group of
touching pairs also has mixed shared tetrahedron, witnessed by the
first star.
There are at most two groups, counting isolated objects individually,
since three would give three disjoint objects. An isolated object uses
at most half. Each star has at most three owners. Indeed for $q=y(Q)$
and $r$ positive owners the six edges carry at least $3q+r(2-q)$,
so $3q+r(2-q)\le6$ with $q\le1$.

A star without a heavy owner uses at most $3/6$. A heavy owner is
unique by Lemma~\ref{lem:heavy}. If its $\OO$ is empty the star still
costs at most half. Otherwise it uses half and has $e(P,Q)\ge1$.
Each other owner contributing a sixth has at least two faces in
its $\OO$, hence at least two exposed faces. The excess for this
star is at most $b_Q/6$ per unit of $y_T$. Summing over its four
faces costs at most $b_Q/6$ since $y(Q)\le1$, even when a triangle
contributes to two stars.

The total deficit is therefore at most $J_{\PP}+\sum_Q b_Q/6$.
Applying \eqref{eq:cut} proves \eqref{eq:overlap}.

\begin{remark}[Why a sixth appears]
The nonheavy local system itself needs this allowance. Take
$\A=\{0\}$, $\OO=\{012,034\}$, $y_{034}=y_{123}=d_{01}=1$ and
$x_{02}=x_{14}=x_{24}=1$. In thirteenths (in lexicographic edge order
on $\{0,\dots,4\}$) use
\[
 u=(0,4,6,4,0,7,9,3,5,0),\quad v_0=3,\quad
 (o_{012},o_{034},o_{234})=(9,3,2).
\]
All omitted entries vanish. The local tests allow margin $3/13$
on the strict price conditions. The deficit costs $2/3$ and only
$1/2$ is available off the shared tetrahedron. This is a limitation
of the local inequalities. No global realizability is needed or asserted.
\end{remark}

\section{Small graphs and an unavoidable overlap}\label{sec:small}
We finish Theorem~\ref{th:mix} by separating the existence of a cheap
cover from the choice of an optimal dual.

\subsection{Independent balanced-cut check through nine vertices}
Kandasamy \cite{kandasamy} establishes $\tau\le2\nu$ for maximum degree
at most ten, which already implies $\tau\le2J$ for $|V(G)|\le11$.
We include an independent check for mixed graphs of order nine that
witnesses a stronger cover structure: on every mixed completion, a
balanced two-coloring cut has at most twice as many monochromatic
active edges as an explicit triangle packing. Select all five-cliques.
Without a mixed tetrahedron, \eqref{eq:overlap} gives $\tau\le2J$.
Otherwise pad with isolates to order nine and label the witness as in
Figure~\ref{fig:graphs}. The cliques $01234,12345,1346$ force 17 of
the 36 edges, leaving $2^{19}=524\,288$ completions.

Permute $1,3,4$, swap $0,5$ and swap $7,8$. This group of order 24
preserves the forced graph. The small-graph checker takes the first
unmarked completion and marks every image, repeating until all masks
are covered. For each of the 47,232 representatives minimize the
number $m$ of monochromatic active edges over the 126 colorings with
four red vertices. Then $\tau\le m$. Search for $\lceil m/2\rceil$
disjoint triangles by trying each first triangle and recursing on
later triangles disjoint from it, reducing the target by one. Every
search succeeds. Thus even $\tau\le2\nu$ holds in the mixed cases.

\subsection{A certificate on the entire optimal face}
Let $M$ be the incidence matrix with triangles as rows and dual prices
as columns, and $c$ the column costs. Suppose a primal $y$ and prices
$u$ satisfy
\begin{equation}\label{eq:primal}
 y,u\ge0,\qquad M^{\mathsf T}y\le c,\qquad Mu\ge\ind,\qquad
 \ind^{\mathsf T}y=c^{\mathsf T}u=j .
\end{equation}
Then $J=j$. For a vector $h$ of interest, a lower bound on
$h^{\mathsf T}u'$ for \emph{every} optimal dual $u'$ follows from
\begin{equation}\label{eq:floor}
  \alpha\ge0,\qquad M^{\mathsf T}\alpha+\lambda c\le h,\qquad
  h^{\mathsf T}u'\ge\ind^{\mathsf T}\alpha+\lambda j .
\end{equation}
Only the first two conditions need checking. Multiply the second by
$u'\ge0$ to get the last.

\begin{proposition}\label{prop:force}
On vertices $1,\ldots,8$ delete from the complete graph exactly
\[
                  12,\ 13,\ 16,\ 17,\ 23,\ 24,\ 25,\ 45 .
\]
Then $J=11/2$. In every optimal dual the prices on
$2678,3467,3567,34678,35678$ are respectively at least
$1,1/2,1/2,1/2,1/2$.
\end{proposition}
\begin{proof}
Take unit primal weights on $278,347,567$ and halves on
$148,158,358,368,468$. Price $2678$ at one, and
$18,48,58,3467,3567,34678,35678$ at one half each.
All unlisted coordinates vanish. These satisfy \eqref{eq:primal}.
To check the price bounds by hand, order the 21 triangles
lexicographically. The seven columns below each contain three consecutive triangles.
\[
\begin{array}{ccccccc}
148&268&347&357&368&468&568\\
158&278&348&358&378&478&578\\
267&346&356&367&467&567&678
\end{array}
\]
Read down each column in turn. For $h$ the unit vector of the indicated
row, the digits in each group below are the corresponding entries of
$\alpha$ in \eqref{eq:floor}.
\begin{center}
\begin{tabular}{@{}rccr@{}}
\toprule
Row & $\alpha$ & $\lambda$ & Lower bound\\
\midrule
$2678$  &\texttt{111 110 111 100 101 000 010}&$-2$&$1$\\
$3467$  &\texttt{210 121 111 100 102 001 110}&$-3$&$1/2$\\
$3567$  &\texttt{120 210 122 100 102 001 010}&$-3$&$1/2$\\
$34678$ &\texttt{121 110 112 100 112 100 010}&$-3$&$1/2$\\
$35678$ &\texttt{211 111 111 100 111 001 110}&$-3$&$1/2$\\
\bottomrule
\end{tabular}
\end{center}
Summing the digits on each price column verifies the required
inequalities. For example the first vector has sum 12 and its sum
on $2678$ is 3, giving $3-2=1$ in that column and
$12-2(11/2)=1$ as the objective. The last four vectors have sum 17.
No secondary minimization occurs in these checks.
\end{proof}

The two owners share $3678$, and $2678$ meets both exactly in $678$.
This proves the last assertion of Theorem~\ref{th:mix}. The displayed
dual already funds the purchase of $18$. The obstruction concerns
the support of an optimal dual.

\subsection{An independent count of the mixed graphs}
The accompanying list has 6,414 isomorphism classes. To verify this
count without trusting a graph isomorphism program, the census checker
finds in each listed graph every pair of five-cliques sharing four
vertices, every face of the intersection and every common neighbor of
the face outside the union. Each placement determines a labeling up
to the 24 permutations above. Their images cover every completion,
and no mask receives two different class indices. Isomorphic listed
graphs would have a common image.

For each graph \eqref{eq:primal} is checked, together with
\eqref{eq:floor} for $h$ equal to $c$ on clique columns and zero
elsewhere, attaining equality at the stored dual. This certifies the
minimum clique expenditure. Of these specific minimizers, 854 contain
two positive five-cliques sharing a tetrahedron and 87 also have a
third block meeting both exactly in a common face. These are counts
of chosen supports. Proposition~\ref{prop:force} uses individual price
bounds to make a statement about \emph{all} optimal supports.

\section{Formal verification and scope}\label{sec:lean}
Three separate Lean~4 builds treat finite simple graphs with decidable
vertex equality and adjacency. They use rational weights, natural
numbers for the two integral parameters and rational casts in mixed
inequalities. The LP values are attained maxima. Since the programs
have rational data and bounded feasible regions, these maxima agree
with their real counterparts. The developments include finite LP
duality and the reductions needed for their stated bounds.

\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Companion & Modules & Lines & Main declaration in \code{Tuza}\\
\midrule
Four-clique cover & 12 & 1,466 & \code{tau_le_two_nuStarK4}\\
Odd-link cover & 35 & 3,603 & \code{k4free_tau_le_two_H}\\
Elementary gap & 29 & 2,826 & \code{four_nuStarK4_le_seven_nu}\\
\midrule
Total & 76 & 7,895 & \\
\bottomrule
\end{tabular}
\end{center}
These are separate build counts. The third includes the sources of the
first (and a shared cut module recurs across all three), so the gross
total counts reused code; bytewise deduplication leaves 63 distinct
files and 6,354 lines. Here are the statements in mathematical
notation, with graph and type parameters suppressed.

\paragraph{Four-clique cover.}
For $\Q\subseteq\operatorname{Cliques}_4(G)$,
\code{tau_le_two_L} proves $\tau\le2L_{\Q}$.
The all-row and empty-row instances are \code{tau_le_two_nuStarK4}
and \code{tau_le_two_nuStar}, giving $\tau\le2L$ and $\tau\le2\nu^*$.
The theorem \code{sharp_K4} gives $(\tau,L,\nu^*)(K_4)=(2,1,2)$.

\paragraph{Odd-link cover.}
Write $\widehat H$ for the companion's \code{H}, with edge and odd-link
rows alone. The statements are \code{H_le_nuStar}, $\widehat H\le\nu^*$
on every graph, and \code{k4free_tau_le_two_H},
$G$ $K_4$-free implies $\tau\le2\widehat H$. In the latter case
$\widehat H=H$ because neither clique family is present.
The statements \code{sharp_W5} and \code{sharp_C7sq} include
$K_4$-freeness and give $(\widehat H,\nu^*,\tau)=(2,5/2,3)$ and
$(7/2,7/2,4)$, respectively.

\paragraph{Elementary gap.}
For any feasible $y$ and any maximum packing of greatest total
$y$-weight, \code{Best.refined} gives $8Y+t_3+3s\le14\nu$.
The lower bound $\nu\le L$ is \code{nu_le_nuStarK4}.
The upper bound $4L\le7\nu$ is \code{four_nuStarK4_le_seven_nu}.
The statements \code{example_coneC7sq} and \code{coneC7sq_ratio}
give $\nu(G_1)=5$, $L(G_1)=7$ and their ratio $L/\nu=7/5$.

\paragraph{Checks.}
All three projects build under Lean 4.37.1 with warnings treated as
errors. Independent \code{leanchecker} kernel replay covers every
listed module. The axiom reports use only \code{propext},
\code{Classical.choice} and \code{Quot.sound}. No proof uses
\code{sorry} or \code{native_decide}. For the sharper estimates
\eqref{eq:Lgain}--\eqref{eq:Jgain} and Theorem~\ref{th:mix}, the
separate Python verifier checks the finite enumerations and rational
certificates. The reductions to those checks and their use in the
proofs are mathematical arguments in this paper.

\appendix
\section{Finite exchanges for the packing bound}\label{sec:enum}
This appendix specifies the finite parts of Lemmas~\ref{lem:first}
and~\ref{lem:prom}. Although a book sender can have arbitrarily many
pages and a promoted member can have arbitrarily many incoming options,
every candidate augmentation touches only a bounded set of local
vertices; we therefore reduce arbitrary configurations to finitely many
canonical patterns by counting \emph{bad tips}---tips for which the
proposed replacement could fail for some compatible supplier---and by
bounding fresh-label failures via uniquely owned packed edges.

\subsection{Conventions and first contacts}\label{app:first}
Normalize a sender, receiver and double as
$A=012$, $R_0=034$, $D=013$. The packed edges are those of the
displayed members. Require all other edges of each proposed private
choice and the third edge of each double to be free. Distinct members
cannot share an edge. An augmentation test uses only the union of
released and certified free edges. List its triangles in increasing
order. After choosing one, recurse on the later triangles avoiding
its edges, until one more triangle than the number released is found
or every branch fails. This method remains valid if further edges
exist elsewhere in the graph.

For a sender with specified gate enumerate each other edge as spine
and each subset of the requested number of tips giving private pages.
For three choices also include all three private faces at one common
outside tip. A larger book contains any required three-page subfamily.
New labels stand for vertices absent from the current configuration.
Within any one test they can be renamed consecutively, preserving all
equalities. The first-exchange enumeration gives the following counts.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Disjoint objects tested & Cases & Failures of augmentation\\
\midrule
Double and receiver choice & 771 & 1\\
Two two-page books, direct page test & 5,329 & 1\\
Distinct strong senders & 396,688 & 0\\
$W$ and strong sender & 172,200 & 0\\
Distinct $W$ senders & 75,532 & 4\\
\bottomrule
\end{tabular}
\end{center}
For a receiver choice use labels through 5, since it introduces at
most one vertex, then allow fresh page tips. Try $D$, the choice and
a sender page, then any three triangles. The only failure has choice
$234$ and sender pages $123,124$. This forces $134$ private as well.
A third page $34x$ at $R_0$ (or $12x$ at $A$) would give the
augmentation $013,124,34x$ (or $013,234,12x$), so both books have
type $W$ and form an excluded pair. The direct two-book test
independently tries one avoiding page at each end of $D$ when both
contacts are gates.

For two sources the third member meets $R_0$ in a vertex, so labels
through 6 suffice before introducing at most six page tips through
12. Enumerate each disjoint second double $B$ using the receiver
and the third member. Try $D,B$ and one page per sender, then any four
triangles. All four failures are \eqref{eq:W} up to relabeling,
with reciprocal tips checked explicitly. A repeated sender needs only
the original five labels for its doubles. Try one page avoiding both,
requiring both contacts to be gates. The single failure again gives
the excluded five-clique. This proves Lemma~\ref{lem:first}.

\subsection{One promoted sender}\label{app:one}
Keep $A,R_0,D$ as above, now with $A$ promoted. Assume $B$ is disjoint
from $D$ and is either a private choice at $R_0$ or an arrival from
a strong member $U$. For the middle and high test allow $U$ of type
$W$ instead. The receiver cannot supply a strong option at $A$.
Indeed if strong it cannot be a tetrahedral $X$ or a book with spine
other than $03$ (both would send $D$ as a strong arrival onto gate
$01$ of $A$, inconsistent with the options at $A$); thus $R_0$ must
be a book with $D$ on its spine, in which case $B$ also uses that
spine. Our target replacement consists of
\[
       D,\quad B,\quad\text{one option at }A,\quad
       \text{one private choice per distinct supplier}.
\]
With $A,R_0$ and those suppliers removed, this gains one.

\paragraph{Book options.}
Use the preceding enumerations of $B$ and, if present, two choices
at $U$ for $W$ or three for strong $U$. Compress new page labels
starting at 7. For each spine $02$ or $12$, test a tip $x$ off $A$
on each old label and one new label. For a private option $C$ require
both remaining edges free. For a strong option orient the two
remaining edges as gate and free edge in both ways. If $U$ supplies
both $B$ and $C$, we need just one of its pages avoiding the three
doubles. For $F$ this always works when the doubles are disjoint.
For a private option or a supplier already present, also test arbitrary
augmentations in the known union.

For a new supplier $S$, a collision among $D,B,C$ or the absence
of a usable $U$ choice counts as possible failure for both $F$ and
$X$. Otherwise enumerate the third vertex of $S$, allowing one
further new label. Its edges avoid the known free and packed edges.
For each candidate book spine $e$ of $S$ other than the gate, and
each usable choice $P$ at $U$ (empty if absent), form the set
\[
   Z_P(e)=\{b: ab\text{ is a free edge of }D,B,C\text{ or }P,\
                        a\in e,\ b\notin e\}.
\]
Only a page with tip in this set can be spoiled. Thus failure for
every $P$ requires all page tips in $\bigcap_P Z_P(e)$. Remove
vertices of $S$ and tips requiring another packed edge. Test each
three-subset by the augmentation search, recording possible $F$
failure only if at least four tips were available. This use of three
pages is safe because any successful replacement in the smaller
union works in the full one.

For a tetrahedral supplier test all three private faces against the
gate \emph{and} the free edges used. A single spoiled spoke opposite
the gate can block both faces avoiding it. In every failure the
outside tip therefore occurs on a used edge and needs no further
label. Test arbitrary augmentations here too.

\paragraph{Counting failures.}
The promotion enumeration gives 578 private or strong configurations
and 412 with $U$ of type $W$, counting both spine choices. In the
latter group at most three $F$ tips fail, all old. When three fail, no
further strong or private option fails. Three $F$ options alone do not
satisfy \eqref{eq:promote}, so this suffices. In the first group, apart
from two configurations treated below, at most three strong tips can
fail and two distinct bad $F$ tips leave no distinct bad private tip.
Here a new label in the count requires special care.

A failed new tip can only be of type $X$. Usually its supplier must
contain a fixed old packed edge. The owner of that edge determines
the tip, so one new label indeed counts at most once. In the 12
configurations where this argument does not apply uniformly, each
failure record has a supplier with two old vertices, the new tip and
no other new labels in its choices. Distinct new tips require distinct
records and suppliers. Test unordered pairs of records, renaming their
new vertices distinctly. Of 40 pairs, 16 have incompatible edge states
and 20 allow six triangles after releasing $A,R_0,U$ and both suppliers.
No three records have all three pairs among the four survivors.
For each surviving pair the only possible old strong tips are 3 and
a second label $y$. Both are necessary to reach four strong options.
Every failure record for $y$ forces $2y$ free. Adding this one edge
to the union permits six triangles without releasing any further
member. The alternative with two $F$ arrivals and a private choice
was already excluded on old labels.

\paragraph{The two exceptions.}
Here $U=356$ has tetrahedron tip 1, $B=345$ or $346$, and the spine
of $A$ is $12$. Old bad tips are $3,5,6$. Each forces $1i$ free for
its tip $i$ and any bad arrival uses gate $2i$. At most one fresh
failure is possible and it is $X$. Thus if all options fail, at least
two old tips $i,j$ have strong suppliers. Write $l$ for the remaining
old tip. The owners of $2i,2j$ differ since $ij$ is packed in $U$.
Release them and $U$, inserting $2ij,1il$ and one choice per owner.
The only free edges in the first two insertions are $1i,1l$. The
owners' third vertices are distinct and outside $0,1,2,3,5,6$
by ownership of packed edges. Rename them 7 and 8. Allow labels
4 and 9 through 13 for additional page tips. Over the six orders of $i,j,l$, all 187,500 pairs of three-choice
families admit disjoint choices avoiding both insertions (checked by
the accompanying repair enumeration).

\paragraph{Tetrahedral promotion.}
Here $A$ sends on $01$, has private choice $01x$ and receives both
$02x,12x$ from the owner of $2x$. Enumerate $x$ and the third vertex
of that owner with one fresh label each, requiring $0x,1x$ free.
The receiver cannot own $2x$. If $U$ owns it, try either arrival
avoiding $D,B$ and then a page of this common $F$ supplier avoiding
all three doubles. Otherwise intersect spoiled-tip sets over all
usable pairs of an arrival and a $U$ choice. Failure requires four
spoiled tips on some spine, or no usable pair. Test all remaining
cases for an arbitrary augmentation. None of the 5,203 tetrahedral
promotion trials leaves an obstruction.

\subsection{Two promoted senders}\label{app:two}
Suppose disjoint $D,B$ arrive from promoted books with at least
three and at least seven $F$ options, respectively. A repeated sender
can choose an $F$ option avoiding both doubles, then a page of its
supplier avoiding all three. With distinct senders choose such an option $C$ at the first and an
avoiding page at its supplier $S$. Note that $S$ differs from both
promoted senders because it has type $F$, and cannot be the receiver
$R_0$: if strong, $R_0$ would send at least one of the two arrivals
back along a gate (since at most one of their distinct packed receiver
edges can be its spine), contradicting the fact that a promoted book
receives only on its spine. Each free edge of $D,B$ can spoil only one
option, and three free edges cannot exhaust an $F$ book. Seek an $F$
option at the second sender avoiding these four insertions. If its
supplier is $S$ the page is already chosen. Otherwise we need one more
page.

In the two-sender enumeration, enumerate both members and doubles as
in Appendix~\ref{app:first}, both spines, the orientation and tip of
$C$,
the third vertex of $S$ and its page spine and tip. Allow a new label
at each choice of a vertex. For the second spine $uv$ try both
orientations, gate $ux$ and free edge $vx$, with $x$ old or new.
A known supplier gate must belong to $S$. Count collisions including
use of that gate by $C$ or its page. For a new supplier try every
third vertex $r$ including one further new label, and both possible
spines. A failure needs at least four spoiled tips. Count each old
$x$ once. For fresh $x$ the test forces $r$ old. Count each possible
ordered pair $(u,r)$ once since the owner of $ur$ determines $x$.
The resulting distribution is
\[
\begin{array}{c|rrrrrrr}
\text{failure bound}&0&1&2&3&4&5&6\\ \hline
\text{configurations}&1316&3172&2740&2386&574&348&16 .
\end{array}
\]
Thus in all 10,552 configurations at least one of seven options
works, completing Lemma~\ref{lem:prom}.

\end{document}